\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{A sharp infrared information law for\\longitudinal DC sensing with ideal pulses}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We quantify the loss of single-use frequency information when a constant signal and stationary Gaussian $1/f$ dephasing couple through the same qubit generator. At fixed interrogation duration and physical ultraviolet cutoff, perfectly balanced sign switching cancels the signal as well as the infrared noise. For every fixed positive pulse budget, the optimal quantum Fisher information tends to zero inversely with the infrared logarithm, with a sharp constant given by a constrained residual-dephasing minimum. With unrestricted ideal switching the constant is exactly $1/e$ after normalization by the noise strength and logarithm. Compactness of finite-switch controls and a uniform subtraction of the zero-frequency singularity give the converse; a perturbation of a balanced minimizer gives the finite-budget sharpness. No independent-shot or many-body sensing assumption is used.
\end{abstract}

\section{Question and calibrated model}
Temporal decoupling can protect coherence against low-frequency noise, as in the optimized pulse sequences of Uhrig~\cite{uhrig}. That protection alone is not a statement about the information retained about a static field: ordinary refocusing cancels a longitudinal DC signal, a limitation explicitly discussed in composite-pulse magnetometry~\cite{aiello} and spatial error-corrected sensing~\cite{layden}. We ask the quantitative question left by a perfectly balanced echo: if imbalance is allowed to depend on the infrared cutoff, how much DC information can an optimal finite ideal pulse budget retain?

Fix $T>0$, ultraviolet frequency $\Omega>0$, strength $A>0$, and infrared frequency $0<\lambda<\Omega$. We consider a qubit with Hamiltonian $H(t)=(\theta+\xi(t))Z/2$, where $\theta$ is an unknown real constant and $\xi$ is centered real stationary Gaussian noise. Ideal instantaneous $X$ pulses toggle both terms by the same real sign function $y:[0,T]\to\{-1,1\}$. A control is parameter-independent. Let $\mathcal S_N$ be the set with at most $N$ switches, either initial sign, and let $\mathcal S_\infty=\bigcup_{N\ge0}\mathcal S_N$. The latter allows a finite but arbitrarily large number of switches per interrogation. Define
\begin{equation}
 g=\int_0^T y(t)\,dt,\qquad Y(\omega)=\int_0^T y(t)e^{i\omega t}\,dt,\qquad
 V_\lambda(y)=A\int_\lambda^\Omega |Y(\omega)|^2\frac{d\omega}{\omega}.
 \label{contract}
\end{equation}
The spectral normalization is fixed by the last expression: $V_\lambda$ is the variance of the random phase. A finite nonnegative even spectrum realizes this convention for each $\lambda>0$. We take a limit of such experiments, not an uncut stationary $1/f$ process of finite variance. The physical cutoff $\Omega$ and $T$ are fixed throughout. Input and final measurement may be optimized for one qubit use; no intermediate observation or separate sensing generator is allowed. A known final rotation is immaterial.

Commutativity of the longitudinal Hamiltonian and the Gaussian characteristic function give the coherence factor $\exp(-V_\lambda/2-i\theta g)$. An input with transverse Bloch radius $b\le1$ has output derivative perpendicular to its Bloch vector, of norm $b|g|e^{-V_\lambda/2}$. The symmetric logarithmic derivative is the derivative vector dotted with the Pauli matrices: the anticommutator with the state yields the required derivative because the two vectors are orthogonal. Thus the quantum Fisher information (QFI), maximized over inputs, is
\begin{equation}
 \mathcal F_\lambda(y)= g^2 e^{-V_\lambda(y)} .
 \label{qfi}
\end{equation}
An equatorial pure input achieves this, and a tangent-axis projective readout at the nominal local parameter attains its Fisher information. This is a local information statement, not global phase unwrapping. If $g=0$, the entire output state is independent of $\theta$; no final measurement recovers the lost DC signal.

\section{Uniform separation of the infrared singularity}
Put $\ell_\lambda=\log(\Omega/\lambda)$ and define
\begin{equation}
 J(y)=\int_0^\Omega \frac{|Y(\omega)|^2-g^2}{\omega}\,d\omega .
 \label{J}
\end{equation}
The signed quantity $J$ is finite even for unbalanced controls. The following bound is also valid for all real measurable $|y|\le1$, which will be useful for the unrestricted-switch limit.
\begin{lemma}
Uniformly over $|y|\le1$,
\begin{equation}
 V_\lambda(y)=A g^2\ell_\lambda+AJ(y)+R_\lambda(y),
 \qquad |R_\lambda(y)|\le \frac{A T^4\lambda^2}{24}.
 \label{renorm}
\end{equation}
Moreover $|J(y)|\le T^4\Omega^2/24$, and $J$ is continuous for $L^1$ convergence within this class.
\end{lemma}
\begin{proof}
Reality of $y$ gives
\[
 |Y(\omega)|^2-g^2=\int_0^T\!\int_0^T y(t)y(s)
                 [\cos(\omega(t-s))-1],ds\,dt .
\]
The inequality $1-\cos x\le x^2/2$ bounds the absolute value by
$\omega^2 T^4/12$, since $\int_0^T\int_0^T(t-s)^2\,ds\,dt=T^4/6$.
Integration proves finiteness, the bound on $J$, and the omitted-interval estimate in \eqref{renorm}. Under $L^1$ convergence, $Y$ and $g$ converge uniformly in frequency. Dominated convergence with $T^4\omega/12$ proves continuity.
\end{proof}
In particular, no estimate loses uniformity when pulse locations approach one another or the endpoints.

\section{Sharp finite-budget law}
For $N\ge1$ let
\begin{equation}
 J_N^*=\min_{\substack{y\in\mathcal S_N\\g=0}}
       \int_0^\Omega |Y(\omega)|^2\frac{d\omega}{\omega}.
 \label{JN}
\end{equation}
For no switches set $J_0=J(1)$.
\begin{theorem}
For the model \eqref{contract}, as $\lambda\downarrow0$,
\begin{align}
 \sup_{\mathcal S_0}\mathcal F_\lambda
 &=T^2 e^{-AJ_0}(\lambda/\Omega)^{AT^2}(1+O(\lambda^2)), \label{ramsey}\\
 \lim_{\lambda\downarrow0} A\ell_\lambda\sup_{\mathcal S_N}\mathcal F_\lambda
 &=e^{-1-AJ_N^*},\qquad N\ge1, \label{finite}
\end{align}
where $0<J_N^*<\infty$ for every fixed finite $N\ge1$. The constants in \eqref{finite} are exact variational constants; no claim that a particular multipulse echo is the balanced optimizer for arbitrary $\Omega T$ is required.
\end{theorem}
\begin{proof}
The set $\mathcal S_N$ is compact in $L^1$. Indeed for each $n\le N$ and initial sign the closed simplex $0\le t_1\le\cdots\le t_n\le T$ maps continuously to a sign control: change in $L^1$ is at most twice the sum of displaced switch lengths. Coincident switches cancel in pairs and endpoint switches affect only the initial or terminal convention, up to null sets. The finite union is compact. Its balanced subset is closed and nonempty by the Hahn echo. By the lemma, the minimum in \eqref{JN} exists. A zero value would make the continuous $Y$ vanish on $(0,\Omega)$, and hence all its moments vanish by analyticity of the Fourier transform of the compactly supported integrable function. Density of polynomials then implies $y=0$ almost everywhere, contrary to $|y|=1$. This proves positivity and finiteness.

Set $x=A\ell_\lambda g^2\ge0$. Equations \eqref{qfi} and \eqref{renorm} give uniformly
\begin{equation}
 A\ell_\lambda\mathcal F_\lambda(y)=x e^{-x} e^{-AJ(y)}(1+O(\lambda^2)).
 \label{norminfo}
\end{equation}
For $N=0$, $g^2=T^2$ and $J(y)=J_0$, which yields \eqref{ramsey}. For $N\ge1$ consider any sequence realizing the asymptotic upper limit of the normalized optimum. The uniform bound on $J$ shows that subsequences with $x\to0$ or $x\to\infty$ have zero normalized limit. On any subsequence with nonzero limit, $x$ is bounded away from zero and infinity after another subsequence, so $g\to0$. Compactness gives a convergent $L^1$ subsequence to a balanced member $y_*$, with $J(y_*)\ge J_N^*$. Since $x e^{-x}\le e^{-1}$, this proves the upper inequality in \eqref{finite}.

For the reverse inequality take an actual balanced minimizer, removing redundant switches. It has at least one genuine interior switch with positive adjacent durations, since both signs occur on positive-measure sets. Shifting that switch by a small amount $h$ changes $g$ by exactly $\pm2h$, until the neighbor is reached. For sufficiently small $\lambda$, choose its displacement to set $g=(A\ell_\lambda)^{-1/2}$. No extra pulse is used. The displaced controls converge in $L^1$ to the balanced minimizer; hence $x=1$ and $J(y)\to J_N^*$. Equation \eqref{norminfo} proves the matching lower.
\end{proof}
The first budget is explicit: balance and at most one pulse force the switch at $T/2$, and
\begin{equation}
 J_1^*=T^2\int_0^{\Omega T} \frac{16\sin^4(u/4)}{u^3}\,du>0 .
 \label{hahnJ}
\end{equation}
The optimum in the infrared limit is not this perfectly balanced probe itself, but a slightly unbalanced one. The optimal gain is of order $\ell_\lambda^{-1/2}$.

\section{Unlimited ideal switching}
\begin{theorem}
Allowing the number of sign switches to depend on $\lambda$,
\begin{equation}
 \lim_{\lambda\downarrow0} A\ell_\lambda
      \sup_{\mathcal S_\infty}\mathcal F_\lambda=\frac1e .
 \label{infty}
\end{equation}
In addition $J_N^*\downarrow0$ as $N\to\infty$.
\end{theorem}
\begin{proof}
For the upper bound let $\eta_\lambda=\Omega/(1+\ell_\lambda)$, which is greater than $\lambda$ for all sufficiently small cutoffs. Keep only frequencies in $[\lambda,\eta_\lambda]$ in the nonnegative variance. The proof of the lemma gives
\[
 V_\lambda(y)\ge A g^2 \log(\eta_\lambda/\lambda)
                   -A T^4\eta_\lambda^2/24 .
\]
Thus even over $|y|\le1$,
\[
 \mathcal F_\lambda\le
 \frac{\exp(A T^4\eta_\lambda^2/24)}
      {e A\log(\eta_\lambda/\lambda)}.
\]
Here $\log(\eta_\lambda/\lambda)=\ell_\lambda-\log(1+\ell_\lambda)\sim\ell_\lambda$, giving the desired upper limit.

For the lower bound put $g_\lambda=(A\ell_\lambda)^{-1/2}$ and $c_\lambda=g_\lambda/T$, which lies in $(0,1)$ for small $\lambda$. Divide the interval into $m$ equal cells, take $+1$ on fraction $(1+c_\lambda)/2$ of each and $-1$ on the rest. This finite sign function has exact gain $g_\lambda$. Its difference from the constant control $c_\lambda$ has zero integral in each cell; subtract the exponential evaluated at the left endpoint of each cell to obtain
\[
 |Y_y(\omega)-Y_{c_\lambda}(\omega)|\le2\omega T^2/m.
\]
Since $|Y_{c_\lambda}|\le g_\lambda$, the difference of squared moduli divided by $\omega$ is bounded by $4g_\lambda T^2/m+4\omega T^4/m^2$. On the fixed band this has integral tending to zero for any $m\to\infty$. The gains agree, and $J(c_\lambda)=c_\lambda^2 J_0\to0$. Consequently $J(y)\to0$, and \eqref{norminfo} with $x=1$ proves the lower limit. Using the same cell construction with $c=0$ shows balanced finite controls with arbitrarily small positive $J$, hence $J_N^*\downarrow0$ by nesting. This is a limit of finite ideal controls, not a physical infinite-rate pulse sequence.
\end{proof}

\section{Filter consistency and the observation boundary}
For clarity connect these conclusions to usual dimensionless pulse filters. Write $u=\omega T$, $z(s)=y(Ts)$ for $0\le s\le1$, $m_j=\int_0^1 s^j z(s)\,ds$, and $F(u)=u^2|\int_0^1 z(s)e^{ius}ds|^2$. If $m_0,\ldots,m_{p-1}=0$ and $m_p\ne0$ then
\[
 F(u)=\frac{m_p^2}{(p!)^2}u^{2p+2}+O(u^{2p+4}).
\]
This follows by Taylor expansion and the evenness of the squared modulus for real $z$. A spectral power $1/\omega^\alpha$ has infrared integrand proportional to $F(u)/u^{\alpha+2}$, convergent iff $\alpha<2p+1$, logarithmic at equality. Ramsey has $p=0$, $F=4\sin^2(u/2)$. All balanced controls have $p\ge1$ but zero DC gain.

For CPMG with $n\ge1$ sign switches at $(2j-1)/(2n)$ and initial positive sign, integration over the intervals and a geometric series give
\[
 iu\int_0^1 z(s)e^{ius}ds
 =(-1)^n e^{iu}-1+2\sum_{j=1}^n(-1)^{j-1}e^{iu(2j-1)/(2n)}
 =[1-(-1)^n e^{iu}][\sec(u/(2n))-1].
\]
The entire signed sum resolves apparent poles of the last expression. Therefore
\[
 F_n(u)=4[\sec(u/(2n))-1]^2
 \begin{cases}
 \sin^2(u/2),&n\text{ even},\\
 \cos^2(u/2),&n\text{ odd}.
 \end{cases}
\]
The leading coefficients are $u^4/(16n^4)$ for odd $n$ and $u^6/(64n^4)$ for even $n$. The $n=1$ expression reduces to $16\sin^4(u/4)$ and gives \eqref{hahnJ}. Increasing even CPMG order reduces its coefficient, not the leading even cancellation power. None of these balanced filters changes the zero DC QFI.

At physical cutoffs, the exact variance for $1/f$ is
\[
 V_\lambda=A T^2 \int_{\lambda T}^{\Omega T} F(u)\,u^{-3}\,du .
\]
Varying $T$ moves both bounds. Hence a fixed dimensionless filter integral ratio is not by itself a lifetime or clock improvement at fixed physical spectrum. More importantly a coherence-only ratio omits the factor $g^2$ in \eqref{qfi}.

The theorem quantifies the standard observation that ordinary decoupling suppresses DC response along with longitudinal noise~\cite{aiello,layden}; it is not a general impossibility claim for driven composite controls or multi-qubit spatially structured sensing. The finite-switch variational constant and unrestricted-switch limit are specific to the exact Gaussian single-generator, one-use model and fixed physical band. No universal time-crystal or many-body threshold, information-rate claim under correlated repetitions, or physical pulse-bandwidth guarantee follows. Optimizing a different sensing generator or a modulated target requires a different forward contract. Here the distinction between preserving a state and preserving an observable parameter is exact: even with arbitrarily many ideal switches the best QFI tends to zero.

\paragraph{Acknowledgment.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}